\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Two-step losses and tail separation in nonhomogeneous chains},pdfauthor={Yan Ru Pei},pdfkeywords={nonhomogeneous Markov chains, singular values, tail sigma-field, decomposition-separation theorem}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Two-step losses and tail separation\\in nonhomogeneous chains}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480330}{https://doi.org/10.5281/zenodo.25480330}}
\begin{document}
\maketitle
\begin{abstract}
For a sequence of finite-dimensional contractions, suppose the $(k+1)$st singular value eventually stays uniformly below one. We prove that long products retain $k$ singular values bounded away from zero from a sufficiently late start exactly when the losses $1-s_k(T_{i+1}T_i)^2$ are summable. The total loss controls the error in transporting orthonormal frames. For centered conditional expectations along a Markov chain with finite layers, summability is equivalent to the tail having exactly $k+1$ atoms. The aligned singular functions recover the atom almost surely. Even when the sum diverges, the same singular value bound gives a version of Sonin's decomposition-separation theorem on finite layers of unbounded size with a full-support reference law. Under the same spectral bound on standard Borel layers, the Markov law maximizes the probability of infinitely many hits and the expected limit superior of uniformly bounded rewards among laws with the same adjacent pair distributions. Both targets and rewards may depend on consecutive pairs.
\end{abstract}

\section{How many directions survive?}

Two orthogonal projections onto perpendicular lines each preserve a direction and their product vanishes. To ask whether the same information survives many steps, one can test consecutive pairs. The question is how to add the losses when the best directions for successive pairs may themselves differ.

Let $T_i:H_i\to H_{i+1}$, $i\ge0$, be contractions between real finite-dimensional Hilbert spaces. Write $s_j$ for singular values in decreasing order, padded by zeros, and $\|\cdot\|$ for the operator norm on maps. For $k\ge1$ put
\[
 P_{m:n}=T_{n-1}\cdots T_m,\qquad D_i=1-s_k(T_{i+1}T_i)^2 .
\]
Empty products are identities. Our only spectral hypothesis is that for some $a$ and $0\le\rho<1$,
\begin{equation}\label{eq:cap}
 s_{k+1}(T_i)\le\rho\qquad(i\ge a).
\end{equation}
There is no prescribed lower bound on $s_k(T_i)$.

To compare directions at different times, suppose $\dim H_i\ge k$ for $i\ge a$. Choose the first $k$ pairs of singular vectors of $T_i$ as columns of isometries $U_i:\R^k\to H_i$ and $V_i:\R^k\to H_{i+1}$. Thus $T_iU_i=V_i\Sigma_i$ with $\Sigma_i$ diagonal. At each intermediate space take an orthogonal polar factor $Q_i$ of the overlap matrix
\[
 B_i=U_{i+1}^*V_i=Q_i(B_i^*B_i)^{1/2},\qquad
 O_{m:n}=Q_{n-1}\cdots Q_m,\qquad J_i=U_iO_{a:i}.
\]
An arbitrary orthogonal extension suffices in the singular case. Each $Q_i$ puts the output coordinates of step $i$ into the input coordinates of the next step.

\begin{theorem}[Transmission and alignment]\label{th:transmission}
For all $m<n$, without a spectral hypothesis,
\begin{equation}\label{eq:necessity}
 \sum_{i=m}^{n-2}D_i\le -2k\ln\big(s_k(P_{m:n})^2\big),
\end{equation}
with $-\ln 0=+\infty$. Under \eqref{eq:cap} and the dimension assumption above, put $\gamma=1-\rho^2$ and $C=1+2/[\gamma(1-\rho)]$. For $a\le m<n$,
\begin{equation}\label{eq:compression}
 \|U_n^*P_{m:n}U_m-O_{m:n}\|\le C\sum_{i=m}^{n-1}D_i .
\end{equation}
Consequently $\sum_i D_i<\infty$ if and only if $\inf_{n>m}s_k(P_{m:n})>0$ for some $m\ge a$. In that case every sufficiently late $m$ works, and for each $m\ge a$ there is a contraction $A_m:H_m\to\R^k$ satisfying
\begin{equation}\label{eq:limit}
 \lim_{n\to\infty}\|P_{m:n}-J_n A_m\|=0,\qquad
 A_m=A_{m+1}T_m,\qquad
 \|A_m J_m-I_k\|\le C\sum_{i\ge m}D_i .
\end{equation}
\end{theorem}

The last loss in \eqref{eq:compression} involves $T_n$ because that map chooses the frame at the destination. The proof bounds the squared sine of the largest principal angle at each step by $2D_i/\gamma$. A component leaving the leading space can affect the leading coordinates later only through a second angle factor. This gives a sum of losses even when their square roots have divergent sum.

For a nonhomogeneous Markov chain, take $T_i$ to predict a centered function of the present from the next state. With finite state sets, \eqref{eq:cap} gives at most $k+1$ tail atoms. Theorem~\ref{th:tail} tests when this bound is attained. Without \eqref{eq:cap} one can still test the tail dimension by grouping the steps along every subsequence. The final example explains why even very long prescribed windows can fail if the tests forget the identities of coordinates from one window to the next.

A second question concerns the way paths separate, even below the upper bound on the number of atoms. Sonin's decomposition-separation theorem for uniformly bounded state counts gives moving sets of states, called jets, that separate paths into classes with mixing inside each class \cite[Theorem~1]{Son96}, \cite[Theorem~1]{Son08}. Theorem~\ref{th:jets} gives a version with \eqref{eq:cap} for a full-support reference law on finite layers of arbitrary sizes. A common partition works for all starts, with finite expected crossings and mixing within each essential jet. For two starts giving the jet positive limiting mass, the ratios of their point probabilities conditional on the jet tend uniformly to one. The key is to round scalar functions of small mean square increment to a bounded number of values. The resulting thresholds also give a comparison on standard Borel layers. Among processes sharing the adjacent pair laws of a chain satisfying the spectral bound, the chain maximizes the probability of hitting prescribed pair targets infinitely often and the expected limit superior of uniformly bounded pair rewards.

\paragraph{Related estimates.}
Saloff-Coste and Z\'u\~niga use singular values in the evolving marginal norms and multiplicative singular value inequalities to bound merging on a fixed finite set \cite[Theorem~3.2 and proof]{SCZ}. We apply the same product inequality to both ways of grouping disjoint pairs. For a comparison in the other direction, the avalanche principle of Duarte and Klein \cite[Theorem~4.1 and Proposition~4.2 of the preprint]{DK} estimates long products using relative gaps and normalized adjacent products. The log-norm error in their Proposition~4.2 grows linearly in the length at fixed parameters. Here \eqref{eq:compression} uses the actual sum of two-step losses for any fixed $\rho<1$. In the case of orthogonal projections the frame rule is the successive polar alignment used in the iterative holonomy of Sj\"oqvist, Kult and \AA berg \cite[Eq.~(22)]{SKA}, up to the convention for closing a path.

\section{Proof of Theorem~\ref{th:transmission}}

\begin{proof}
\emph{Loss in disjoint pairs.}
Fix a parity and group the product into pairs $T_{i+1}T_i$ starting at indices of that parity, leaving singletons at the ends as needed. The norm of the $k$th exterior power is the product of the first $k$ singular values. Since each factor is a contraction,
\[
 s_k(P_{m:n})^{2k}\le \|{\textstyle\bigwedge}^k P_{m:n}\|^2
 \le \prod_{i\ \mathrm{paired}}(1-D_i).
\]
For $s_k(P_{m:n})>0$ take logarithms, use $-\ln(1-u)\ge u$ and sum over the two parities. This proves \eqref{eq:necessity}. The zero case is immediate.

\medskip
\noindent\emph{The angle at one intermediate space.}
For $i\ge a$ put $U=U_{i+1}$, $V=V_i$, and $t=s_k(U^*V)$. The two cross-projection norms satisfy
\[
 b_i:=\|(I-UU^*)V\|=\|U^*(I-VV^*)\|=\sqrt{1-t^2}
\]
by squaring and using the singular values of $U^*V$. We claim
\begin{equation}\label{eq:angle}
 1-s_k(T_i)\le D_i,\qquad b_i^2\le 2D_i/\gamma .
\end{equation}
The first inequality follows from $s_k(T_{i+1}T_i)\le s_k(T_i)\le1$. For the second we may assume $D_i<1$. Take a unit vector $x$ in a leading $k$-dimensional right singular space of $T_{i+1}T_i$. Set $y=T_ix$ and $p=1-\|y\|^2$. With $d_V=\|(I-VV^*)y\|$ and $d_U=\|(I-UU^*)y\|$, the first step gives
\[
 p\ge\gamma\|(I-U_iU_i^*)x\|^2,\qquad
 d_V^2\le\rho^2\|(I-U_iU_i^*)x\|^2 .
\]
Applying the bound on the complement of $U$ at the second step yields
\[
 D_i\ge 1-\|T_{i+1}y\|^2\ge p+\gamma d_U^2
 \ge \gamma(p+d_V^2+d_U^2).
\]
The images $y$ span a $k$-space since $s_k(T_{i+1}T_i)>0$. The $k$th largest eigenvalue of $UU^*+VV^*$ is $1+t$. Indeed its nonzero eigenvalues are those of the Gram matrix of $[U\ V]$, namely $1\pm s_j(U^*V)$ with zeros discarded. By min-max some such $y$ satisfies
\[
 d_V^2+d_U^2\ge (1-t)\|y\|^2 .
\]
Hence $D_i\ge\gamma[p+(1-t)(1-p)]\ge\gamma(1-t)$, proving \eqref{eq:angle}.

\medskip
\noindent\emph{Following a vector.}
Start with a unit vector $x_m$ and put $x_{i+1}=T_ix_i$, $z_i=U_i^*x_i$, $h_i=\|x_i-U_i z_i\|$. The component perpendicular to the columns of $U_i$ maps into the orthogonal complement of $V_i$ with norm at most $\rho h_i$. Thus
\begin{align}
 h_{i+1}&\le b_i+\rho h_i,\label{eq:outside}\\
 \|z_{i+1}-Q_i z_i\|&\le D_i+b_i^2+\rho b_i h_i .\label{eq:inside}
\end{align}
Indeed the leading block $B_i\Sigma_i$ differs from $Q_i$ in norm by at most $\|\Sigma_i-I_k\|+\|B_i-Q_i\|\le D_i+1-t\le D_i+b_i^2$, where $t=s_k(B_i)$. The remaining contribution to $z_{i+1}$ is at most $\rho h_i$ times the second cross-projection norm.

If $x_m=U_m z_m$, iterating \eqref{eq:outside} and summing translates of the sequence $b$ with geometric weights gives
\[
 \Big(\sum_{i=m}^{n-1}h_i^2\Big)^{1/2}
 \le \frac{1}{1-\rho}\Big(\sum_{i=m}^{n-1}b_i^2\Big)^{1/2}.
\]
Telescoping \eqref{eq:inside} in orthogonal coordinates and applying Cauchy--Schwarz now gives
\[
 \|z_n-O_{m:n}z_m\|
 \le \sum_{i=m}^{n-1}\left(D_i+\frac{b_i^2}{1-\rho}\right)
 \le C\sum_{i=m}^{n-1} D_i .
\]
Taking the supremum over unit $z_m$ proves \eqref{eq:compression}. On this $k$-space $P_{m:n}$ therefore has minimum gain at least $1-C\sum_{i\ge m}D_i$. Together with \eqref{eq:necessity} this proves the equivalence.

\medskip
\noindent\emph{The limit.}
Assume $\sum_i D_i<\infty$. For arbitrary unit $x_m$ we have
\[
 h_i\le \rho^{i-m}+\sum_{j=m}^{i-1}\rho^{i-1-j}b_j .
\]
This upper bound belongs to $\ell^2$ by \eqref{eq:angle} and the same geometric estimate. In particular $h_i\to0$ uniformly in $x_m$. By \eqref{eq:inside} the increments of $O_{a:i}^*z_i=J_i^*P_{m:i}x_m$ have a summable majorant independent of $x_m$. Thus $A_m=\lim_n J_n^*P_{m:n}$ exists in operator norm and is a contraction. The vanishing perpendicular component gives the first assertion of \eqref{eq:limit}. The product law gives the second. Conjugating the comparison in \eqref{eq:compression} by the two frame changes and passing to the limit gives the third.
\end{proof}

\paragraph{Observing the product.}
Under the summability and spectral assumptions of Theorem~\ref{th:transmission}, let $R_n:H_n\to H$ be uniformly bounded linear maps to one Hilbert space. By \eqref{eq:limit}, norm convergence of $R_nJ_n$ implies norm convergence of $R_nP_{m:n}$ for every $m\ge a$. The converse needs convergence of $R_nP_{m:n}$ for just one sufficiently late $m$. Indeed $A_mJ_m$ is then invertible, so multiplying on the right by $J_m(A_mJ_m)^{-1}$ recovers $R_nJ_n$ up to an error tending to zero. Even a fair bit changing sign deterministically at every step has $D_i=0$ for $k=1$ while the product in the fixed sign coordinates alternates.

For nonzero maps $S_i$ normalized by $T_i=S_i/\|S_i\|$, the product of norms is a separate scalar factor. For example, if $b>1$ and $\sum_i(\ln\|S_i\|+\Delta\ln b)$ converges, then for each fixed $m$ the multiplier $b^{(n-m)\Delta}\prod_{i=m}^{n-1}\|S_i\|$ tends to a positive finite limit.

\section{Reading the tail from singular functions}

Let $Z_i$ be a Markov chain on finite sets $S_i$ with law $\Prb$ and marginals $\mu_i$. We work modulo null sets. Use the actual marginal inner products and the unscaled maps
\[
 H_i=L^2_0(\mu_i),\qquad T_i f=\E[f(Z_i)\mid Z_{i+1}],\qquad
 \T=\bigcap_n\sigma(Z_j:j\ge n).
\]
The subscript $0$ denotes centered functions. We identify $H_i$ with the corresponding subspace of path $L^2$ by evaluation at $Z_i$. For a frame $J_i$, the row $J_i(Z_i)$ lists its $k$ column functions evaluated at the current state.

\begin{theorem}[Tail dimension and labels]\label{th:tail}
For $k\ge1$, under \eqref{eq:cap},
\[
 \sum_i D_i<\infty\quad\Longleftrightarrow\quad
 \dim L^2_0(\T)=k .
\]
In this case the tail consists of $k+1$ atoms modulo null sets. Starting the frame construction sufficiently late, $J_i(Z_i)$ converges in $L^2$ and almost surely to the row of an orthonormal basis of $L^2_0(\T)$. Assigning each row to the nearest of the $k+1$ limiting rows eventually identifies the tail atom almost surely.

Without any spectral assumption, $\dim L^2_0(\T)\ge k$ if and only if for every strictly increasing sequence of times $(n_j)_{j\ge0}$,
\begin{equation}\label{eq:subsequence}
 \sum_{j\ge0}\big(1-s_k(P_{n_j:n_{j+2}})^2\big)<\infty .
\end{equation}
\end{theorem}

A classical way to recognize a tail event is to threshold its posterior probability given the current state, as in Iosifescu \cite[\S2.2, Eq.~(2)]{Ios}. The assertion here concerns the singular functions obtained from successive pairs of layers. For a long-transition test of tail triviality in total variation see \cite[Theorem~4(2)]{Ios72}.

\begin{proof}
Write $\mathcal F_i=\sigma(Z_0,\ldots,Z_i)$ and $\mathcal G_i=\sigma(Z_j:j\ge i)$. By the Markov property $P_{m:n}f$ is the orthogonal projection of $f(Z_m)$ onto $L^2(\mathcal G_n)$. In particular the image lies in $H_n$.

\medskip
\noindent\emph{A necessary test for every grouping.}
Let $F$ have $k$ orthonormal centered tail functions as columns, so $F$ is an isometry from $\R^k$ into path $L^2$. The columns of
\[
 M_m=\E[F\mid Z_m]=\E[F\mid\mathcal F_m]
\]
converge to those of $F$ in $L^2$ and almost surely by martingale convergence. In particular $\delta_m=\|M_m-F\|\to0$. For every $n>m$, projection onto $L^2(\mathcal G_n)$ fixes $F$, giving
\[
 \|P_{m:n}M_m-F\|\le\delta_m .
\]
Since $\|M_m\|\le1$, the product has minimum gain at least $1-\delta_m$ on the range of $M_m$, of dimension $k$ for large $m$. This bound is uniform in $n>m$. Apply \eqref{eq:necessity} to the maps $P_{n_j:n_{j+1}}$ from a sufficiently late index onward to get \eqref{eq:subsequence}. Applying the same gain bound to $k+1$ columns with $n=m+1$ excludes that many orthonormal centered tail functions under \eqref{eq:cap}.

Conversely, if $\dim L^2_0(\T)<k$, then for fixed $m$ the path-space maps $P_{m:n}$ converge in operator norm to the restriction of tail projection to $H_m$. Indeed reverse martingale convergence holds on a finite basis. This limit has rank less than $k$, so we can choose the times recursively with $s_k(P_{n_j:n_{j+1}})\le1/2$. Each term in \eqref{eq:subsequence} is then at least $3/4$. This proves the assertion without a spectral assumption.

\medskip
\noindent\emph{Sufficiency on the original sequence.}
Assume \eqref{eq:cap} and $\sum_i D_i<\infty$. Then $\dim H_i\ge k$ eventually by zero padding. Increase $a$ accordingly. In path space the cross Gram matrix of the frames at $n$ and $m$ equals $J_n^*P_{m:n}J_m$ in layer coordinates. By \eqref{eq:compression} this differs from $I_k$ in norm by at most $C\sum_{i=m}^{n-1}D_i$. Thus
\[
 \E\|J_n(Z_n)-J_m(Z_m)\|^2\le 2kC\sum_{i=m}^{n-1}D_i .
\]
The rows are Cauchy in $L^2$. Their limit gives $k$ orthonormal centered functions measurable in every $\mathcal G_m$, hence in the tail. They form a basis by the upper bound already proved. Including constants gives dimension $k+1$. Indeed a partition into positive-mass sets gives that many independent indicators, and a partition of maximal size consists of atoms since any nonatom can be split. Their indicators span $L^2(\T)$.

\medskip
\noindent\emph{Almost sure convergence.}
Use the limiting basis for $F$ and its posteriors for $M_i$. In layer coordinates let $R_i=(I-J_iJ_i^*)M_i$. The identity $M_i=T_i^*M_{i+1}$ follows by conditioning first on $Z_{i+1}$ and using the Markov property. On the orthogonal complement of $V_i$, $T_i^*$ has norm at most $\rho$ and takes values perpendicular to $U_i$. Hence, writing $\|\cdot\|_{\HS}$ for the Hilbert--Schmidt norm,
\[
 \|R_i\|_{\HS}^2
 \le \rho^2\|(I-V_iV_i^*)M_{i+1}\|_{\HS}^2
 \le \frac{\rho^2}{\gamma}\big(\|M_{i+1}\|_{\HS}^2-\|M_i\|_{\HS}^2\big).
\]
The last inequality uses the loss of at least $\gamma$ times the squared norm on that complement. Summing gives $\sum_i\E\|R_i(Z_i)\|^2<\infty$ over late indices, so $R_i(Z_i)\to0$ almost surely. Both frames and posteriors converge to $F$ in path $L^2$, so $J_i^*M_i\to I_k$. Eventually
\[
 J_i=(M_i-R_i)(J_i^*M_i)^{-1}.
\]
Almost sure convergence follows from that of the posteriors. The limiting rows on distinct atoms differ because the columns together with constants span every atom indicator. Their minimum separation is positive, proving the nearest-row assertion with arbitrary tie breaking.
\end{proof}

\section{Tail separation and infinite visits}\label{sec:jets}

An almost surely stabilizing label can have infinite expected switch count.
A finite expectation is useful because the cost of each switch depends only
on an adjacent pair law. It therefore survives a change of the path law
that preserves those pairs.

Let $Z_i$ be a Markov chain on standard Borel spaces $S_i$ with law $\Prb$
and marginals $\mu_i$. Include the constants in the transfer by writing
\[
 \widehat T_i f=\E[f(Z_i)\mid Z_{i+1}],\qquad
 \widehat T_i\colon L^2(\mu_i)\longrightarrow L^2(\mu_{i+1}).
\]
Thus $\widehat T_i=1\oplus T_i$ in the decomposition into constants and
centered functions. Write $s_{j+1}(A)=\inf_{\dim L\le j}\|A|_{L^\perp}\|$
also in infinite dimensions. Throughout this section assume that for some
integer $r\ge1$ and $0\le\rho<1$,
\begin{equation}\label{eq:jetgap}
 s_{r+1}(\widehat T_i)=s_r(T_i)\le\rho
 \qquad\text{for all sufficiently large }i .
\end{equation}

Following Sonin \cite[pp.~7--8]{Son08}, a \emph{jet} $J$ is a sequence of
measurable sets $J_i\subseteq S_i$. It is a \emph{strap} if
\[
 \sum_i \E\big|\one_{J_{i+1}}(Z_{i+1})-\one_{J_i}(Z_i)\big|<\infty .
\]
A jet is negligible if $\mu_i(J_i)\to0$. Straps are closed under finite
Boolean operations, since a change requires at least one input to change.

\begin{theorem}[Separation and comparison]\label{th:jets}
Under \eqref{eq:jetgap} the following hold.
\begin{enumerate}
\item The tail $\T$ has $c\le r$ atoms modulo null sets. For each
$B\in\T$ there is a strap $J$ with
$\one_{J_i}(Z_i)\to\one_B$ almost surely.
\item Let $X$ under law $Q$ have the same adjacent pair laws as $Z$.
For measurable $A_i\subseteq S_i\times S_{i+1}$,
\[
 Q\big((X_i,X_{i+1})\in A_i\ \text{infinitely often}\big)
 \le \Prb\big((Z_i,Z_{i+1})\in A_i\ \text{infinitely often}\big).
\]
Consequently for any uniformly bounded measurable pair rewards $f_i$,
\[
 \E_Q\limsup_i f_i(X_i,X_{i+1})\le \E\limsup_i f_i(Z_i,Z_{i+1}).
\]
\item Suppose each $S_i$ is finite and $\mu_i$ has full support.
There is one partition into jets $J^0,J^1,\ldots,J^c$ for all starts,
meaning arbitrary initial distributions at arbitrary times with the same
transition kernels. All jets are straps for every start. Under $\Prb$ the
essential jets $J^1,\ldots,J^c$ have positive limiting masses.
For every start $J^0$ is negligible and almost surely the path eventually
stays in one essential jet.

For two starts $Q,Q'$ giving $J^a$, $a\ge1$, positive limiting mass, the
conditional probabilities below are eventually positive throughout $J_i^a$ and
\begin{equation}\label{eq:jetmix}
 \sup_{y\in J_i^a}\left|
 \frac{Q(Z_i=y\mid Z_i\in J_i^a)}{Q'(Z_i=y\mid Z_i\in J_i^a)}-1
 \right|\longrightarrow0 .
\end{equation}
Among finite partitions with these properties the essential jets are unique
up to permutation and symmetric differences that are negligible straps
for every start.
\end{enumerate}
\end{theorem}

Part 3 gives the probabilistic conclusions of Sonin's decomposition-separation
theorem \cite[Theorem~1]{Son08} under a spectral assumption allowing
unbounded finite layer sizes. Part 2 for state targets is Feinberg's
inequality in complementary form \cite[Theorem~3, (5)--(6)]{Son96}.
The spectral hypothesis concerns just the Markov law $\Prb$.

On finite layers Theorem~\ref{th:tail} also counts the atoms. For $r\ge2$,
$c=r$ exactly when $\sum_i(1-s_r(\widehat T_{i+1}\widehat T_i)^2)<\infty$.
For any $j\ge2$, $c\ge j$ exactly when the analogous series at index $j$
converges on \emph{every} increasing subsequence of times, taking the
intervening products as steps. Indeed the constant contributes one singular
value $1$, so the centered indices are $r-1$ and $j-1$, respectively.
If the marginal support has fewer than $j$ points infinitely often, the
single-time approximations to tail functions below exclude $j$ atoms,
and zero padding gives infinitely many unit losses on the original sequence.

\subsection{Moving thresholds}

For real random variables $Y_i$ on a finite interval or a forward half-line of integer times put
\[
 V(Y)=\sup_{n_0<\cdots<n_k}\sum_{\ell=0}^{k-1}
     \E|Y_{n_{\ell+1}}-Y_{n_\ell}|^2 ,
\]
using finite deterministic subsequences. This is finite for bounded forward
or reverse martingales by orthogonality. For a $[0,1]$-valued forward
supermartingale, conditioning at $u<v$ gives
\[
 \E|Y_v-Y_u|^2\le \E(Y_v^2-Y_u^2)+2\E(Y_u-Y_v),
\]
which telescopes. A $1$-Lipschitz function preserves finiteness of $V$.

We first give the square-variation argument for finitely many possible
values in a prescribed interval, adapting the switching construction of
\cite[Theorem~3 and \S5]{Son08}. We will need a uniform distance between
the thresholds and those values.

\begin{lemma}\label{lem:jetswitch}
Suppose $W_i\in G_i$ almost surely for deterministic sets $G_i$ having
at most $N$ points in an open interval $I$ of width $w>0$.
On a finite or infinite interval of times there are deterministic $d_i\in I$
at distance at least $w/(2\cdot5^N)$ from $G_i$ and the endpoints of $I$,
such that
\[
 \sum_i \Prb\big(\one_{\{W_i>d_i\}}\ne\one_{\{W_{i+1}>d_{i+1}\}}\big)
 \le C_N V(W)/w^2,\qquad C_0=1,\quad C_N=50+25C_{N-1}\quad(N\ge1).
\]
\end{lemma}
\begin{proof}
For $N=0$ use the midpoint. Each crossing costs a jump of at least $w$.
For $N\ge1$ take the two open subintervals with relative coordinates
$(1/5,2/5)$ and $(3/5,4/5)$. Call one full at time $i$ if it contains
$N$ points of $G_i$. Begin in the subinterval opposite the first one
ever full, choosing either if neither ever fills. Whenever the active
subinterval fills, switch to the other one at that very time.

On each resulting run the active subinterval contains at most $N-1$ points.
Induction there gives the required distance and bounds crossings internal
to all runs by $25 C_{N-1}V(W)/w^2$. Indeed the sum of the variations on
the runs is at most $V(W)$ by concatenating nearly maximizing subsequences
on any finite collection of runs.

For a switch at time $n$ let $j<n$ be the preceding switch time or, for
the first switch, the first time either subinterval was full. At $j$ the
subinterval we now enter contained all the points of $G_j$ in $I$.
At $n$ the one we leave contains all the points of $G_n$ in $I$.
Thus if $W_n\in I$ then $|W_n-W_j|\ge w/5$. If $W_n\notin I$ and there
is a crossing then $|W_n-W_{n-1}|\ge w/5$, since the preceding threshold
was at least $w/5$ from the boundary. The deterministic intervals $[j,n]$
have disjoint interiors, as do the intervals $[n-1,n]$ separately.
Each family therefore contributes at most $25V(W)/w^2$ in expectation.
\end{proof}

\begin{lemma}[Rounding under the spectral bound]\label{lem:jetround}
Let $Y_i=f_i(Z_i)\in[0,1]$ satisfy $V(Y)<\infty$. In every open interval
$I\subset(0,1)$ there are deterministic thresholds $d_i\in I$ such that
$\{f_i>d_i\}$ form a strap.
\end{lemma}
\begin{proof}
Fix a time $i$ satisfying \eqref{eq:jetgap}, and put
$e_i=\E|Y_{i+1}-Y_i|^2$, $\gamma=1-\rho^2$.
We can round $Y_i$ to an endpoint of one of at most $r+1$ intervals
partitioning $[0,1]$, with squared error in expectation at most
$(r+1)e_i/\gamma$.

Indeed, for $\delta>0$ start at $a=0$ and increase $b$ up to $1$ until
the tent $g_{a,b}(t)=\max(0,\min(t-a,b-t))$ satisfies
$\E g_{a,b}(Y_i)^2=e_i/\gamma+\delta$. This expectation varies continuously.
Restart at $b$ whenever the target is reached, retaining the final remainder.
If $r+1$ tents reached the target, their evaluations at $Y_i$ would be
orthogonal with equal norms. Any combination $g$ of these tents with unit
Euclidean coefficient vector is $1$-Lipschitz by disjointness of the
interiors. Conditional expectation minimizes squared error, so
\[
 \|g(Y_i)\|_2^2-\|\widehat T_i g(Y_i)\|_2^2
 \le \E|g(Y_i)-g(Y_{i+1})|^2\le e_i .
\]
On this $(r+1)$-dimensional span the squared norm ratio is therefore at
least $1-e_i/(e_i/\gamma+\delta)>\rho^2$, contradicting \eqref{eq:jetgap}.
Rounding to the nearest endpoint costs the sum of the squared tent norms,
including the remainder. Let $\delta\downarrow0$ using compactness of the
endpoint lists padded with repeated endpoints and continuity of the cost.

The rounded $W_i$ take at most $r+2$ values each. Round arbitrarily to a
constant at the finitely many earlier times. Then
$D=\sum_i\E|W_i-Y_i|^2<\infty$ and $V(W)\le3V(Y)+6D$ by splitting each
increment into three terms. Lemma~\ref{lem:jetswitch} gives thresholds
at a fixed positive distance $h$ from these values. The two threshold
indicators disagree with probability at most $\E|W_i-Y_i|^2/h^2$.
Each disagreement affects at most two crossings, proving the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{th:jets}}

\paragraph{Tail events.}
Write $\mathcal F_i=\sigma(Z_0,\ldots,Z_i)$, using completed fields.
For $F\in L^2(\T)$ the Markov property gives
$M_iF=\E[F\mid Z_i]=\E[F\mid\mathcal F_i]\to F$ almost surely and in $L^2$.
On any fixed finite-dimensional tail subspace this $L^2$ approximation
is uniform on the unit sphere. By contractivity of conditional expectation,
$\|\widehat T_i M_iF-F\|_2\le\|M_iF-F\|_2+\|M_{i+1}F-F\|_2$.
Thus a subspace of dimension $r+1$ would contradict \eqref{eq:jetgap}
on its image under $M_i$. A probability space with $L^2$ dimension
$c\le r$ consists of $c$ atoms modulo null sets, as splitting a nonatom
increases the number of disjoint positive-mass sets.
For $F=\one_B$ use Lemma~\ref{lem:jetround} on $M_iF$ with
$I=(1/3,2/3)$. Almost sure convergence gives the required membership limit.

\paragraph{Pair targets.}
Put $H_i=\{(Z_i,Z_{i+1})\in A_i\}$, $H=\limsup_i H_i$ and
\[
 q_i(Z_i)=\Prb\Big(\bigcup_{j\ge i} H_j\,\Big|\,\mathcal F_i\Big).
\]
These state functions form a bounded supermartingale since the events
decrease. Its almost sure limit is $\one_H$, by domination of
$\Prb(H\mid\mathcal F_i)$ and convergence of the expectations to $\Prb(H)$.
Lemma~\ref{lem:jetround} gives a strap $K_i=\{q_i>d_i\}$ with
$1/3<d_i<2/3$, hence $\one_{K_i}(Z_i)\to\one_H$ almost surely.

A successful pair may be unpredictable at its first state.
At its second state we can use the disjoint events of a last success,
\[
 \sum_i \Prb(H_i,\,Z_{i+1}\notin K_{i+1})
 \le 3\sum_i \E[\one_{H_i}(1-q_{i+1}(Z_{i+1}))]
 =3\sum_i\Prb\Big(H_i\cap\bigcap_{j>i} H_j^c\Big)\le3 .
\]
Both the left side and the expected switches of $K$ are unchanged for $X$.
Consequently its membership stabilizes almost surely and infinitely many
hits force eventual membership by Borel--Cantelli. The latter has probability
$\lim_i\mu_i(K_i)=\Prb(H)$. For rewards rescaled to $[0,1]$ integrate the
comparison for $A_i=\{f_i>t\}$ over $0<t<1$. Pathwise the set of thresholds
exceeded infinitely often has length equal to the limsup.

\paragraph{One partition for all starts.}
Assume now the hypotheses of part 3. For the tail atoms $B_a$ apply
Lemma~\ref{lem:jetround} to $M_i\one_{B_a}$ with $I=(2/3,3/4)$.
The resulting straps $L^a$ are disjoint since the posteriors sum to one.
Their indicators converge almost surely to $\one_{B_a}$.

For every point start $z=(m,x)$ consider
\[
 Y_i^z(y)=\Prb(Z_m=x\mid Z_i=y),\qquad
 b_{z,a}=\Prb(Z_m=x\mid B_a).
\]
For $i\ge m$ the Markov property gives
$Y_i^z(Z_i)=\Prb(Z_m=x\mid\sigma(Z_k:k\ge i))$.
Reverse martingale convergence gives limit $b_{z,a}$
on $B_a$. For each integer $j\ge1$ apply Lemma~\ref{lem:jetround} to
$|Y_i^z(Z_i)-b_{z,a}|$ with $I=(1/(2j),1/j)$. Intersect the resulting strap
with $L^a$. This negligible strap covers every point of $L_i^a$ with
discrepancy at least $1/j$ for $i\ge m$.

Enumerate these straps as $C^\ell$, $\ell\ge1$, and choose strictly increasing
$N_\ell$ so that the mass of $C^\ell$ at $N_\ell$ plus its expected switches
from then on is at most $2^{-\ell}$. The union
$U_i=\bigcup_{N_\ell\le i} C_i^\ell$ is a strap since this bound includes
the cost of introduction. It also bounds each later mass of that term,
so dominated convergence gives $\mu_i(U_i)\to0$. Set $J_i^a=L_i^a\setminus U_i$
and give the remainder to $J_i^0$. The almost sure limits are unchanged
and $Y_i^z\to b_{z,a}$ uniformly on $J_i^a$ for each $z$.

Every start at $m$ has bounded density on the future relative to $\Prb$,
since $\mu_m$ has finite full support. This transfers the almost sure
limits and finite expected switch counts. We may represent each $B_a$
by eventual residence in $J^a$ under all starts. For the law $Q_z$ from $z$,
Bayes' formula gives uniformly on $J_i^a$
\[
 \frac{Q_z(Z_i=y)}{\mu_i(y)}
 =\frac{Y_i^z(y)}{\mu_m(x)}\longrightarrow
 \frac{Q_z(B_a)}{\Prb(B_a)} .
\]
Finite mixtures give the same limit formula for every start. Dividing by
the corresponding jet masses proves \eqref{eq:jetmix} and eventual
positivity whenever both limiting masses are positive.

\paragraph{Uniqueness.}
Let $C$ be the eventual residence event of an essential jet in any other
such partition. It lies in $\T$ and has positive $\Prb$-mass. If $Q_z(C)>0$,
\eqref{eq:jetmix} for $Q_z$ and $\Prb$, together with convergence of the
jet masses, gives $Y_i^z\to\Prb(Z_m=x\mid C)$ uniformly on this jet.
Hence $\Prb(Z_m=x\mid\T)$ is constant on $C$. If $Q_z(C)=0$ the same
conditional probability vanishes there, since its integral over $C$ is zero.
By conditioning on $Z_m$ and using the Markov property, the constancy
extends to every event of $\mathcal F_m$, then to all path events by the
monotone class theorem. Applied to tail events this makes $C$ an atom.
The two lists of eventual events thus agree up to permutation modulo null
sets. Corresponding symmetric differences are straps with almost surely
vanishing indicators under every start, as required. \hfill$\square$

\section{What prescribed windows can miss}\label{sec:windows}

In \eqref{eq:subsequence} we can choose the next time after inspecting a long product. Can one instead prescribe a sufficiently fast growing window and inspect its entire law, up to a change of coordinates? The following construction allows a different relabeling in each window.

\begin{proposition}\label{prop:windows}
Fix $d\ge3$ and any nondecreasing integer function $f(n)\ge n+1$ with finite values. There are two chains of $d$ fair bits with uniform marginals and strictly positive, commuting, reversible transition matrices. For every $n\ge2$ the laws on $[n,f(n)]$ agree after one simultaneous permutation of the $d$ coordinates throughout that window. One chain has trivial tail. In the other, $d-2$ coordinates stabilize almost surely and their limits are independent fair tail bits.
\end{proposition}

\begin{proof}
Begin at time $2$ with the uniform distribution on $\{-1,1\}^d$. Independently across steps and coordinates multiply each sign by a random sign of mean $c_{n,\ell}$ at step $n$ in coordinate $\ell$. The one-bit matrix is
\[
 K_c(x,y)=\frac{1+cxy}{2},\qquad x,y\in\{-1,1\}.
\]
For $0<c<1$ these matrices are strictly positive and symmetric, and $K_c K_{c'}=K_{cc'}$. Their tensor products therefore have the required properties.

Choose $N_1\ge2$ and integers $N_{j+1}>\max\{2N_j,f(2N_j)\}$. Set $c_{n,\ell}=1-n^{-6}$ except on the step intervals $N_j\le n<2N_j$, where a single coordinate has mean $1-1/(jN_j)$. In the first chain choose that coordinate cyclically through $1,\ldots,d$. In the second alternate between $1$ and $2$. The window starting at $n$ uses steps $n$ through $f(n)-1$. If it meets interval $j$, then $n<2N_j$, so $f(n)\le f(2N_j)<N_{j+1}$. Thus it meets at most one such interval. A permutation matching the exceptional coordinate, together with uniformity of the starting law, identifies the window laws.

For each nonempty subset $A$ of coordinates the Walsh function $x\mapsto\prod_{\ell\in A}x_\ell$ has one-step eigenvalue $\prod_{\ell\in A}c_{n,\ell}$. In the first chain each exceptional interval contributes $1/j$ to the sum of $1-c_{n,\ell}$ for the selected coordinate. Every coordinate therefore loses a divergent harmonic subseries on an arithmetic progression. Since $\ln c\le -(1-c)$, all centered Walsh modes from a fixed time decay to zero. These modes span the centered functions at that time. For a centered function of a finite prefix, conditioning first on its last state gives the same decay of its projections onto distant futures by the Markov property. Its tail projection is zero. Density of finite-prefix functions proves tail triviality.

In the second chain each coordinate $\ell\ge3$ flips at step $n$ with probability $n^{-6}/2$. The sum is finite, giving almost sure stabilization. The limiting vector is uniform by convergence and uniformity of the marginals, and it is tail measurable.
\end{proof}

Any statistic invariant under these window permutations gives identical answers on the two chains. This includes rank budgets for sums of arrays with prescribed matrix cuts between whole layers and a common grid and congruence rule at every entry. Relabel the target with the law. A permutation merely relabels entries and permutes rows and columns at each cut, and its inverse takes every admissible decomposition back. The example leaves open tests that track named coordinates consistently across windows. It lies outside \eqref{eq:cap} for $k=1$, since every coordinate correlation tends to one.

Each finite segment also has a zero-field ferromagnetic Ising representation, since $K_c(x,y)=\exp(Jxy)/(2\cosh J)$ for $J=\operatorname{arctanh} c$. These couplings are unbounded along the sequence.

\end{document}